\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=23mm,headheight=15pt]{geometry}
\usepackage{iftex}
\ifPDFTeX
\usepackage[T1]{fontenc}
\else
\usepackage{fontspec}
\fi
\usepackage{amsmath,amssymb,amsthm,xcolor,fancyhdr}
\usepackage[expansion=false]{microtype}
\usepackage{hyperref}
\definecolor{navy}{HTML}{15334B}
\definecolor{teal}{HTML}{006C70}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
 pdfauthor={Przemysław Lepiarz},pdftitle={Fractional obstruction packing and the Ptolemaic gap}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\per}{\operatorname{per}}
\newcommand{\dd}{\delta}
\newcommand{\gap}{\Delta}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{navy}Fractional obstruction packing\\[4pt]
and the Ptolemaic gap\par}
\vspace{7pt}
{\large Przemysław Lepiarz\par}
\vspace{4pt}
{\small\color{teal}18 December 2026 \enspace$\cdot$\enspace Preprint 3.0}
\end{center}
\begin{abstract}
Let $\nu$ be the fractional packing number of minimal obstructions to
three-colouring in a fixed decomposition of a graph $G$ with $\chi(G)>3$ into $t$ triangles.
We prove the sharp bound $\Delta(G)\ge11\nu/20$, strict for $t>6\nu$.
Two decompositions of the same graph can give different values of $\nu$.
When $\nu=o(t)$, the gap is at least $3\nu/4-(1+o(1))\nu^2/t$.
The coefficient of the correction is sharp even for connected graphs
with growing $\nu$. If $\mu$ is the minimum number of edge deletions
needed for three-colourability, the lower bound gains a term
$c(\mu-\nu)$. Compactness gives an absolute $c>0$ without a numerical
value. We deduce a stability criterion.
\end{abstract}

\section{The sharp finite bound}
Let $\mathcal T$ be a decomposition of the edge set of a finite simple
graph $G$ into $t$ triangles. Assume $\chi(G)>3$. A pseudometric $d$ on
$V(G)$ is admissible if it satisfies the Ptolemy inequality and the mass
inequality
\[
 d_{ij}d_{k\ell}\le d_{ik}d_{j\ell}+d_{i\ell}d_{jk},\qquad
 4\sum_{i<j} w_i w_j d_{ij}\le\left(\sum_i w_i\right)^2
 \quad(w_i\ge0).
\]
The first inequality holds for all choices of four vertices. For a
triangle $T$, write $\dd_T=9/4-\per_d(T)$, where $\per_d(T)$ is the sum
of its three side lengths. Unit weights on the vertices of $T$ give
$\dd_T\ge0$. Put $B=\sum_{T\in\mathcal T}\dd_T$ and
$\gap(G)=\min_d B$. The admissible set is closed and $d_{ij}\le1$ by
the mass inequality with two unit weights, so the minimum exists.

An \emph{obstruction} is an inclusion-minimal subfamily
$\mathcal A\subseteq\mathcal T$ whose union is not three-colourable.
Define
\[
 \nu=\nu(\mathcal T)=\max\left\{\sum_{\mathcal A}\lambda_{\mathcal A}:
 \lambda_{\mathcal A}\ge0,\quad
 \sum_{\mathcal A\ni T}\lambda_{\mathcal A}\le1
 \quad(T\in\mathcal T)\right\}.
\]
This is a finite linear programme. Obstructions can share triangles and
vertices. Let $\mu$ be the minimum number of monochromatic edges in a
three-colouring of the vertices, equivalently the minimum number of edges
whose deletion makes $G$ three-colourable. Every obstruction contains a
triangle with a repeated colour in any three-colouring. Summing over the
obstructions with the packing weights shows that the number of such
triangles is at least $\nu$. In particular, $1\le\nu\le \mu$ and
$\nu\le t$.

\begin{thm}\label{finite}
For every fractional packing number $\nu$,
\[
 \boxed{\displaystyle\gap(G)\ge 11\nu/20.}
\]
The coefficient is sharp for every positive integer $\nu$, including
among connected graphs. The inequality is strict if $t>6\nu$.
\end{thm}
\begin{proof}
Take an optimal packing. The admissible pseudometric restricts to
each obstruction. By \cite[Theorem 1]{v}, every obstruction has total
deficit at least $11/20$, strictly more for an obstruction of size
at least seven. Summing with the packing weights gives $B\ge11\nu/20$.
Indeed, each triangle has capacity one and non-negative deficit.

There are two further useful estimates. Let $s$ be the smallest
deficit in the full decomposition and put $e_T=\dd_T-s$.
For an obstruction $\mathcal A$ of size $n$, the pointwise part of
\cite[Theorem 1]{v} for $n\ge7$ and the basic bound for $n\le6$ give
\[
 \sum_{T\in\mathcal A}e_T\ge
 11/20-(\lfloor n/2\rfloor+4)s.
\]
Here the minimum deficit in $\mathcal A$ is at least $s$ and
$n\le\lfloor n/2\rfloor+4$ for $n\le6$.
Alternatively, use one global minimum-deficit triangle as the reference
for every obstruction. The three-triangle argument of
\cite[Appendix A]{v} gives $\sum_{T\in\mathcal A}e_T>11/20-11s$,
even when the reference is outside $\mathcal A$. Thus
\[
 B\ge 11\nu/20+(t/2-4\nu)s,\qquad
 B>11\nu/20+(t-11\nu)s .
\]
For the first estimate we used
$\sum_{\mathcal A}\lambda_{\mathcal A}|\mathcal A|\le t$.

For strictness when $t>6\nu$, the second estimate settles $s=0$.
If $s>0$ and some obstruction of positive packing weight has size
at least seven, the initial summation is strict. Otherwise the total
unused triangle capacity is at least $t-6\nu>0$, contributing at
least $(t-6\nu)s$. Evaluate at a minimiser.

Finally, take $m$ copies of the four-triangle equality example of
\cite[Section 4]{u} and identify a single vertex of the same colour
across all copies. The three-point construction works simultaneously
on all copies and has total deficit $11m/20$. Each copy contains an
obstruction, giving $\nu\ge m$. The proved lower bound forces
$\nu=m$ and equality.
\end{proof}

\paragraph{Dependence on the decomposition.}
The gap depends only on the edge set, since $B=9t/4-\sum_{ij\in E(G)}d_{ij}$.
We can therefore replace $\nu$ in Theorem~\ref{finite} by its maximum
over all triangle decompositions of $G$. The choice can matter.

Take $K_{2,2,2}$ with parts $01,23,45$. Its edges have two partitions
\[
 P=(024,035,125,134),\qquad Q=(025,034,124,135).
\]
Add two centres, one for each of $024,035$. For each centre $z$ and
each vertex $v$ of its assigned triple add a triangle $zvw$ with a
fresh vertex $w$. Use these same six triangles with either partition.

With $P$, each assigned triple and its three added triangles contain
a four-clique. These two families share no triangle, so $\nu\ge2$.
Omit one added triangle per centre. Colouring by parts extends to
both centres and all private vertices, so every obstruction meets
one of the two omitted triangles. Hence $\nu=2$.

With $Q$, any two of its triangles admit a colouring that extends
to all six added triangles. For pairs $12,13,14,23,24,34$ in the
displayed order of $Q$, use the following colour strings on vertices
$0,\ldots,5$, respectively.
\[
 001212,\quad120112,\quad122110,\quad121201,\quad121021,\quad101122.
\]
Each assigned triple uses at most two colours, leaving a colour for
its centre. Thus each obstruction uses at least three triangles of
$Q$, giving $3\nu\le4$ by capacity. Conversely, any three triangles
of $Q$ force the colouring by parts. The three vertices outside the
omitted triple form a clique, and each omitted vertex sees both
outside vertices in the other parts. Adding the three triangles at
either centre now prevents a proper colouring. For each of the four
choices of omitted triple, take an obstruction inside this family.
Use each centre twice and give each choice weight $1/3$. Every
triangle of $Q$ has load at most one and every added triangle has
load at most $2/3$. This proves $\nu=4/3$.

\section{Asymptotic bound and stability}

\begin{thm}\label{pack}
There is an absolute constant $c>0$ such that, uniformly as $\nu/t\to0$,
\[
 \boxed{\displaystyle
 \gap(G)\ge\frac{3\nu}{4}+c(\mu-\nu)
             -(1+o(1))\frac{\nu^2}{t}.}
\]
If $\mu=\nu$, then $\gap(G)\le3\nu/4$. If in addition some colouring
attaining $\mu$ uses the same pair of colours on every triangle with a
repeated colour, then
\[
 \gap(G)\le\frac{3\nu}{4}-\frac{\nu^2}{t+\nu}.
\]
\end{thm}

For fixed integer $\nu=m$ and $t\to\infty$, it follows that
$\gap(G)\to3m/4$ if and only if $\mu=m$ eventually. Indeed, each strict
inequality $\mu>m$ gives $\mu-m\ge1$. Under the common-pair condition the
two bounds also determine the first correction, even when $\nu$ grows.
For $\nu=1$ the starting point is Grenfell's argument \cite{g}. The
local estimate below measures the excess on any obstruction relative to
one reference triangle shared by all obstructions. Its error is uniform
in the size and number of the obstructions.

\section{The local estimate}
Choose a reference triangle $R$ of minimum deficit $s=\rho^2$ in
$\mathcal T$ and write $e_T=\dd_T-s\ge0$. For $\rho<1/2$ use the
coordinates from \cite[Appendix A]{c}. For every vertex $v$ they give
$u(v)\in[0,1]^3$ with $\sum_i u_i(v)=2$, and a common scale $K$ with
\[
 \frac34\le K\le\frac34+\frac{2\rho}{1-2\rho},\qquad
 d(v,w)/K\le u_i(v)u_j(w)+u_j(v)u_i(w)\quad(i\ne j).
\]
Averaging over the three index pairs gives
$d(v,w)/K\le1-(\mathbf 1-u(v))\cdot(\mathbf 1-u(w))/3\le1$.
Colour each vertex by an index attaining $h_v=\min_i u_i(v)$, with
one choice at each tie. Let $m_T$ count monochromatic edges of $T$
in this colouring and put $m_{\mathcal A}=\sum_{T\in\mathcal A}m_T$.

\begin{lem}\label{cost}
For all sufficiently small $\rho$, there are a common constant $c_0>0$
and a nonnegative function $\epsilon(\rho)\to0$ as $\rho\downarrow0$
such that, for every obstruction,
\[
 \sum_{T\in\mathcal A} e_T
 \ge 3/4-(2+\epsilon(\rho))\rho+c_0(m_{\mathcal A}-1).
\]
Also $e_T\ge c_0m_T$ for every triangle in the decomposition.
\end{lem}
\begin{proof}
Put $D_T=3-\per_d(T)/K\ge0$, so that
$e_T=KD_T-3(K-3/4)-s$. For heights $a,b$ of two vertices in $T$,
the local inequalities of \cite[Lemma 2]{b}, with the heights there
rescaled by $3/2$, give
\[
 D_T\ge g(a,b)=a(1-3b/4),\qquad
 D_T\ge f(a,b)=1-a-b+3ab/2
 \quad\text{if the two colours agree}.
\]
The certificate in \cite{b} verifies these tests in the 72 rows of
\texttt{local.json}, each at 27 corners. Since $h_v\le2/3$, we have
$D_T\ge h_v/2$ for every $v\in T$. The minimum of the bilinear
function $f$ on $[0,2/3]^2$ is $1/3$, as seen at the four corners.
Thus if a colour repeats, then $D_T\ge1/3$ and $e_T\ge1/8$ for
sufficiently small $\rho$. Since $m_T\le3$, we then have $e_T\ge m_T/24$
on every triangle.

\paragraph{Four triangles and the equality cases.}
Let $D_4$ be the largest sum of $D_T$ on at most four triangles of
$\mathcal A$. We show
\begin{align}
 D_4&\ge1, \label{four}\\
 D_4\longrightarrow1,\quad \rho\longrightarrow0
 &\quad\Longrightarrow\quad m_{\mathcal A}=1
 \quad\text{eventually}. \label{rigid}
\end{align}
We give the local argument from \cite[Propositions 4 and 8]{g}
with all incidences taken inside $\mathcal A$, since $R$ may lie
outside it. Call a vertex shared if it belongs to at least two
triangles of $\mathcal A$. By minimality, each triangle has at least
two shared vertices. Otherwise a colouring after removing that triangle
could be extended to its private vertices. Some triangle $T=(x,y,p)$
has shared vertices $x,y$ of the same colour $I$. If all shared
vertices in each triangle had distinct colours, the private vertices
could be coloured independently to complete a proper colouring.
Choose triangles $U,V$ other than $T$ through $x,y$, respectively.
They are distinct because two triangles share at most one vertex.
Write $a=h_x\ge b=h_y$.

If $U,V$ meet at a vertex of height $z$, then
\[
 D_U+D_V\ge
 \begin{cases}
 (a+b)(1-3z/4), & z\le b,\\
 a+z(1-3(a+b)/4), & z\ge b.
 \end{cases}
\]
These bounds follow from $g(a,z)+g(b,z)$ and $g(a,z)+g(z,b)$,
respectively. The first is decreasing and the second is nondecreasing
in $z$. At $z=b$ their common value plus $f(a,b)$ is
$1+3b(a-b)/4$.
If $U,V$ are disjoint, choose another shared vertex in each and let
$z$ be the greater of their heights. A fourth triangle $Z$ contains
a vertex with that height. Indeed, the chosen vertex cannot belong
to $T$ because its triangle already meets $T$ in $x$ or $y$, and
it cannot belong to the other of $U,V$ by disjointness. We obtain
\[
 D_T+D_U+D_V+D_Z\ge f(a,b)+(a+b)(1-3z/4)+z/2.
\]
The right side minus one is affine in $z$. At $z=0$ and $z=2/3$
its values are, respectively,
\[
 3ab/2,\qquad
 \frac{(1-3a/2)(1-3b/2)+(3a/2)(3b/2)}{3}.
\]
Both are nonnegative, which proves \eqref{four}.

Suppose now that $D_4\to1$ and $\rho\to0$. Pass to a subsequence
with fixed colours and incidences at the chosen positions, and with
convergent coordinates and distances there. In the rest of the equality
analysis the variables denote their limiting values.
In the disjoint case a zero at the second endpoint would require
$(a,b)=(2/3,0)$, since $a\ge b$. But in that case $g(a,0)>f(a,0)$
on $T$, which would make the actual sum greater than one whenever
the affine bound equals one. Hence equality requires $z=0$ and
$ab=0$, so $b=0$.
In the intersecting case the two slopes and the term $3b(a-b)/4$
show that equality requires either $b=z=0$ or $a=b=z>0$.
Here the second slope is positive unless $a=b=2/3$, in which case
$z\ge b$ forces $z=b$ anyway.

To exclude $a=b=z>0$, observe that every triangle outside $T,U,V$
has $D\to0$ uniformly, since any such triangle could be included as
the fourth. The three intersection vertices occur only in $T,U,V$,
because each has positive limiting height and $D\ge h/2$.
If all three other vertices were private, the union of $T,U,V$
could be recoloured by giving the intersection vertices distinct
colours and filling the private positions. This would give a proper
colouring of $\mathcal A$. Therefore at least one of the three other
vertices is shared with a triangle outside $T,U,V$, and that vertex
has limiting height zero.

A vertex of height zero is called pure. Its coordinate vector has
zero in its colour and one in the other two entries. In a triangle
with a pure vertex of colour $k$, let $P=\mathbf 1-u(v)$ and
$Q=\mathbf 1-u(w)$ for the other two vertices. If $i,j$ are the
colours distinct from $k$, the two normalised sides to the pure
vertex sum to at most $2-P_k-Q_k$. The third side is at most
$P_k+Q_k+P_iQ_j+P_jQ_i$ by the coordinate inequality with indices
$i,j$. Thus
\[
 D\ge1-P_iQ_j-P_jQ_i .
\]
If the pure vertex lies in $U$ or $V$, both other vertices have
height $a$, so every entry of $P$ is at most $1-a$ and
$P_iQ_j+P_jQ_i\le1-a$. This gives $D\ge a>g(a,a)$.
If it lies in $T$, then the other two vertices both have colour $I$.
Each distribution has entry $1-a$ at $I$ and off-colour entries
at most $\min(a,1-a)$. Each subtracted product is at most $a(1-a)$,
giving $D_T\ge1-2a+2a^2>f(a,a)$. Either strict inequality contradicts
equality in the sum.

In the remaining cases the limiting values are $D_T=1-a$,
$D_U=a$, and $D\to0$ uniformly outside that pair. This follows
from $b=z=0$, the lower bounds on $D_T,D_U$, and the fact that any
third triangle can be added to the pair. Every triangle outside the
pair therefore has three distinct colours eventually. Since $y$ is
pure of colour $I$ in the limit, the coordinate inequality bounds
the normalised length of $xy$ by $a$. The other two lengths are
at most one. The perimeter forces equality, so that the lengths
of $xy,xp,yp$ are $a,1,1$. In particular, $u_I(p)=1$, so $p$ has
a colour $H$ different from $I$. For $a=0$, $D_U\to0$ as well,
and $xy$ is the only monochromatic edge.

For $a>0$, let $J$ be the remaining colour. The bound for $xp$ with
indices $J,H$ is the weighted mean of $u_J(x),u_H(x)$ with weights
$u_H(p),u_J(p)$, whose sum is one. At most one of the entries at
$x$ can equal one since $u_I(x)=a>0$. To attain the length one,
all weight must fall on that entry. Since $H$ is a minimum index
at $p$, this forces
\[
 u(x)=(a,1-a,1),\qquad u(p)=(1,1,0),\qquad 0<a\le1/2
\]
in the order $I,J,H$. The bound on $a$ follows because it is a
minimum entry. The vertex $x$ occurs only in $T,U$ since it has
positive height. Any other shared vertex of $U$ is pure because it
occurs outside $T,U$. Two such vertices cannot have the same colour,
since their normalised distance would be zero, giving $D_U\ge1$.
One of them, say $z'$, must have colour $J$. Otherwise recolouring
$x$ with $J$, retaining the other shared colours, and filling private
vertices in $T,U$ would give a proper colouring. In $U=(x,z',q)$
the normalised length of $xz'$ is at most $1-a$. Its perimeter forces
that length to equal $1-a$ and the other lengths to equal one.
The length of $xq$ implies $u_H(q)=0$: use the coordinate bound
with $I,J$ to obtain $1\le a u_J(q)+(1-a)u_I(q)\le1$.
Thus $q$ is pure of colour $H$. Again $xy$ is the only monochromatic
edge. The argument applies on a further subsequence of any proposed
sequence violating \eqref{rigid}, which proves that assertion.

\paragraph{The term linear in $\rho$.}
Let $E_4$ be the largest sum of $e_T$ on at most four triangles of
$\mathcal A$. We claim that, uniformly,
\begin{equation}\label{first}
 E_4\ge3/4-2\rho-o(\rho).
\end{equation}
For $\rho=0$ this follows from \eqref{four}. Otherwise, if \eqref{first}
fails, take a sequence $\rho\downarrow0$ with
$E_4<3/4-(2+\varepsilon)\rho$ for a fixed $\varepsilon>0$.
The relation between $D_T$ and $e_T$ gives $D_4\to1$. Pass to a
subsequence as in the equality analysis and work along that sequence.
We give the first-order calculation of \cite[Section 5]{c}, including
which triangles supply the displacement estimates.

Write $vw=d(v,w)$, and use $I,J,H$ also for the reference vertices.
Their sides are $3/4+O(\rho)$. In fact, for reference sides $a',b',c'$,
the mass test with weights $(1,1+u,1-u)$, with the last two weights
at the endpoints of the side $a'$ and the sign chosen so that the linear term
is positive, gives $(b'-c')^2\le4a'\rho^2$ upon taking
$|u|=|b'-c'|/(2a')\le1/2$. Apply this bound to each pair of sides
and use the reference perimeter $9/4-\rho^2$. A vertex pure in the
limit approaches its reference vertex in distance. This follows
from $d(v,r_i)\le L\ell_i u_i(v)$ in the coordinate construction
of \cite[Appendix A]{c}, where $L=\sqrt K$ and
$\ell_i=\sqrt{d(r_i,r_j)d(r_i,r_k)/d(r_j,r_k)}$ stay bounded.

For any point $p$ set $c'=pH$, $A=pI+pJ$, and $C=IH+JH$.
The mass tests with weights $(1,1,1,w)$ and $(1,1,1+w,w)$
on $I,J,H,p$ give, respectively,
\[
 w(A+c'-3/2)\le \rho^2+w^2/4,\qquad
 w(A+C+c'-3)\le \rho^2+(1-c')w^2 .
\]
Minimising the right sides divided by $w>0$ gives
\begin{equation}\label{masses}
 A+c'\le3/2+\rho,\qquad A+C+c'\le3+2\rho\sqrt{1-c'} .
\end{equation}
The triangle inequality gives $A+C\ge9/4-\rho^2$. Consequently
$(\sqrt{1-c'}+\rho)^2\ge1/4$, so every such distance satisfies
$c'\le M=3/4+\rho-\rho^2$.

For $v$ approaching $I$, put $l=vI$, $\alpha_J=vJ-IJ$ and
$\alpha_H=vH-IH$. Splitting the unit mass at $I$ into $1-w$
at $I$ and $w$ at $v$ gives
\[
 \alpha_J+\alpha_H\le-l+wl+\rho^2/w=-l+o(\rho).
\]
Take $w=\min(1,\rho/\sqrt l)$ for $l>0$ and $w=1$ for $l=0$.
Ptolemy gives $IH\,\alpha_J-IJ\,\alpha_H\le l\,JH$.
Combining the two bounds yields
$(IH+IJ)\alpha_J\le l(JH-IJ)+o(\rho)=o(\rho)$, and likewise
$\alpha_H\le o(\rho)$. If $w'$ approaches $J$ and $k=w'J$,
Ptolemy gives $IJ\,vw'\le vJ\,w'I+lk$. Expanding the product,
using $|\alpha_J|\le l$ and $|w'I-IJ|\le k$, gives
\[
 vw'\le IJ+\alpha_J+(w'I-IJ)+O(lk).
\]
Summing on a triangle approaching the three distinct reference
vertices, with displacements $l_1,l_2,l_3$, gives
\begin{equation}\label{moves}
 \dd\ge \sum_i l_i-O\Big(\sum_{i<j}l_i l_j\Big)-o(\rho).
\end{equation}
In particular, its deficit is at least $l_1-o(\rho)$, because the
product terms are $o(1)(l_2+l_3)$. It is also at least
$(1-o(1))(l_1+l_2)-o(\rho)$.

For $v$ approaching $H$ and any $p$, add the Ptolemy inequalities
for $pv$ using the reference pairs $HI$ and $HJ$. With the notation
of \eqref{masses} this gives
\[
 C(pv-c')\le vH\, A+c'(vI+vJ-C)
 \le vH(3/2+\rho-2c')+o(\rho).
\]
The second bound uses the mass splitting at $H$ and \eqref{masses}.
After dividing by $C$, the bound for $pv$ is increasing in $c'$ for
large indices because $vH\to0$. Substituting $M$ and using
$3/2+\rho-2M\le0$ gives $pv\le M+o(\rho)$.

If $a=0$, both $x,y$ approach $I$. The side $xy$ is at most
$xI+yI$, and each of $xp,yp$ is at most $M+o(\rho)$ by the last
bound with $I$ in place of $H$. The distinct triangles $U,V$ have
$D\to0$. By $D\ge h/2$ and the repeated-colour test, each approaches
three distinct reference vertices. They supply the deficits
$xI-o(\rho)$ and $yI-o(\rho)$ by \eqref{moves}. Thus the sum of
the three deficits is at least $9/4-2M-o(\rho)$.

If $a>0$, write $U=(x,z',q)$ as above. Both $y$ and $z'$ are
shared, so choose a triangle of $\mathcal A$ outside $T,U$ through
each. Count it once if the choices coincide. They all have $D\to0$
and approach three distinct reference vertices. Set $l=yI$ and
$k=z'J$. Since $xy/K\to a$ and $xz'/K\to1-a$, we have
$xI/K\to a$ and $xJ/K\to1-a$. Ptolemy for $IJ$, followed by the
individual displacement estimates, gives
\[
 xy\le xI+(1-a+o(1))l+o(\rho),\qquad
 xz'\le xJ+(a+o(1))k+o(\rho).
\]
For example $IJ\,xy\le xI\,yJ+xJ\,l$, and $yJ-IJ\le o(\rho)$.
The bound for vertices approaching distinct reference points gives
$yp+z'q\le C+o(1)(l+k)+o(\rho)$. The chosen outside triangles
cover the displacement terms by \eqref{moves} since both limiting
coefficients $1-a$ and $a$ are less than one. This holds also when
one triangle covers both $l$ and $k$.

Apply \eqref{masses} to $x$ in place of $p$, so $A=xI+xJ$ and
$c'=xH$. Put $\lambda=(pH+qH)/C=o(1)$. Applying the Ptolemy
bound for a point approaching $H$ to $xp$ and $xq$, respectively,
now bounds the sum of the two perimeters less the chosen outside
deficits by
\begin{align*}
 A+C+2c'+\lambda(3/2+\rho-2c')+o(\rho)
 &\le 3+c'+2\rho\sqrt{1-c'}+\lambda(3/2+\rho-2c')+o(\rho)\\
 &\le 15/4+2\rho-3\rho^2+o(\rho).
\end{align*}
The derivative $1-\rho/\sqrt{1-c'}-2\lambda$ is positive on
$[0,M]$ for sufficiently small $\rho$, so we may substitute $M$.
Then $\sqrt{1-M}=1/2-\rho$ and the term with $\lambda$ is
nonpositive. Subtracting the bound from $9/2$ gives a sum of
deficits at least $3/4-2\rho-o(\rho)$.

In both cases we have used at most four triangles. Subtracting their
reference deficits costs at most $4\rho^2$, contradicting the
assumed bound on $E_4$. This proves \eqref{first} with a single
nonnegative error function $\epsilon(\rho)\to0$.

\paragraph{Extra monochromatic edges.}
By \eqref{rigid}, there is $\eta>0$ such that $D_4\ge1+\eta$
when $\rho$ is sufficiently small and $m_{\mathcal A}\ge2$.
Otherwise a sequence with $\rho\to0$ and $D_4\to1$ would contradict
\eqref{rigid}. Since $K\to3/4$, we obtain $E_4\ge3/4+\gamma$ for
some $\gamma>0$. For $2\le m_{\mathcal A}\le36$, choose
$c_0\le\gamma/35$. For $m_{\mathcal A}>36$ use
$\sum_{T\in\mathcal A}e_T\ge m_{\mathcal A}/24$ and $c_0\le1/48$.
Indeed, $m_{\mathcal A}/24\ge3/4+(m_{\mathcal A}-1)/48$ in that
range. For $m_{\mathcal A}=1$ use \eqref{first}. The same choice
of $c_0$ satisfies the triangle bound.
\end{proof}

\section{Summing the local estimates}
\begin{proof}[Proof of Theorem~\ref{pack}]
Fix optimal packing weights. Apply Lemma~\ref{cost} to each
obstruction. On each triangle use $e_T\ge c_0m_T$ on the residual
weight $1-\sum_{\mathcal A\ni T}\lambda_{\mathcal A}$.
Each monochromatic edge is then counted with total weight one.
Their number is at least $\mu$. Adding $t\rho^2$ gives
\[
 B\ge 3\nu/4+c_0(\mu-\nu)+t\rho^2-(2+\epsilon(\rho))\nu\rho.
\]
Choose $\rho_0>0$ so that the lemma holds on $[0,\rho_0]$ with
$\epsilon\le1$. For $\rho\ge\rho_0$ we have
$B\ge t\rho_0^2\ge t\rho_0^2/2+\mu\rho_0^2/6$, since $\mu\le3t$.
This suffices for $c=\min(c_0,\rho_0^2/6)$ and small $\nu/t$.
For $3\nu/t\le\rho\le\rho_0$ the two terms involving $\rho$ have
nonnegative sum. In the remaining range replace $\epsilon(\rho)$
by its supremum on $[0,3\nu/t]$, with $\epsilon(0)=0$.
Completing the square gives the correction
$-(1+o(1))\nu^2/t$.

If $\mu=\nu$, a colouring attaining $\mu$ has exactly $\nu$
triangles with repetitions and each has one monochromatic edge.
Indeed, their number is at least $\nu$ by fractional packing and
at most $\mu$ by counting monochromatic edges. Mapping colours to
three equilateral points of side $3/4$ gives $B=3\nu/4$. For the
common-pair case, write $A,C$ for the repeated triangles' two
colours and put
\[
 v=1/2-h,\qquad d_{AC}=1-v^2,\qquad
 d_{AB}=d_{BC}=(1+v)/2,\qquad h=\nu/(t+\nu).
\]
Here $0\le h\le1/2$. These distances satisfy the triangle inequality,
since $1-v^2\le1+v$. The Ptolemy inequality follows because there
are at most three distinct points. With a repeated point, its left
side either vanishes or occurs as one term on the right. The matrix
$(1-2d_{ij})$ on the three colours equals
$qq^\top+(1-v^2)pp^\top$ for $q=(-v,1,-v)^\top$ and
$p=(1,0,-1)^\top$, so the mass inequality holds after aggregating
weights at each colour. At $h=0$ the same argument gives the
equilateral witness. The deficit is
$B=3\nu/4-2\nu h+(t+\nu)h^2$, since a triangle with distinct
colours has deficit $h^2$ and a repeated triangle has perimeter
$2(1-v^2)$. Substituting $h$ proves the upper bound.
\end{proof}

\begin{cor}[Stability]
For $\nu=o(t)$, the relation $\gap(G)/\nu\to3/4$ holds if and
only if $\mu/\nu\to1$. Moreover, if an admissible sequence satisfies
$B=3\nu/4-\nu^2/t+o(\nu^2/t)$, then
\[
 t\rho/\nu\to1,\qquad \mu-\nu=o(\nu^2/t).
\]
\end{cor}
\begin{proof}
For any colouring the equilateral witness gives a loss of $3/4$
for each monochromatic edge, so $\gap(G)\le3\mu/4$. Together
with Theorem~\ref{pack} this proves the equivalence.
The assumed expansion of $B$ excludes both ranges $\rho\ge3\nu/t$
in the proof of that theorem, since they give $B\ge3\nu/4$.
In the remaining range $\epsilon(\rho)\nu\rho=o(\nu^2/t)$, so
\[
 B\ge 3\nu/4-\nu^2/t+t(\rho-\nu/t)^2
       +c(\mu-\nu)-o(\nu^2/t).
\]
Both nonnegative terms are therefore $o(\nu^2/t)$.
\end{proof}

\begin{cor}\label{sharp}
Let $b(t,m)$ be the minimum gap among connected graphs with a
decomposition into $t$ triangles and packing number at least $m$.
For integers $1\le m=o(t)$,
\[
 b(t,m)=3m/4-(1+o(1))m^2/t.
\]
\end{cor}
\begin{proof}
For the lower bound apply the proof of Theorem~\ref{pack} with
the packing weights rescaled to sum to $m$. That proof uses only
the triangle capacities and $\mu\ge m$, so the bound is uniform
even over graphs with packing number greater than $m$.
For the upper bound when $t\ge4m$, take $m$ copies of the example
of \cite[Section 4]{u}. Each copy has triangles $012,034,135,236$
and contains the four-clique on $0,1,2,3$. Identify all vertices
labelled $0$, and attach $t-4m$ triangles at that vertex, with two
new vertices in each. The copies are triangle-disjoint, and each
contains an obstruction, so $\nu\ge m$. In each copy colour
$\{0,1,6\}$ with $A$, $\{3\}$ with $B$, and $\{2,4,5\}$ with $C$.
Extend the colouring to the added triangles with three distinct
colours on each. Only $012$ has a repeated colour in each copy,
and its colour pair is $A,C$. Thus $\mu\le m$ and $\mu=\nu=m$.
Theorem~\ref{pack} gives the required upper bound.
\end{proof}

\paragraph{Connected cubic graphs with growing resistance.}
Take two cycles of even length $n\ge4$ with corresponding vertices
joined by rungs. Delete $m/2<n$ rungs for even $m\ge2$. To each of
the $m$ exposed endpoints attach a new copy of $K_4$ with one edge
subdivided, joining the endpoint to the subdivision vertex by a
bridge. The result is a simple connected cubic graph $X$ on
$t=2n+5m$ vertices, whose vertex stars give a triangle decomposition
of the line graph $L(X)$. The five stars of each attached copy
cannot be properly three-coloured. If they could, each colour
would occur five times in the stars. Internal edges count twice,
so each colour would have to occur on the single bridge. Choosing
a minimal obstruction in each copy gives $\nu\ge m$.

Colour the remaining rungs and the bridges with $C$, and each cycle
alternately with $A,B$. In each copy use a proper edge-colouring of
$K_4$ with $A$ on the edge that was subdivided, and give both halves
of that edge colour $A$. Only the subdivision star repeats a
colour, with the pair $A,C$. Thus $\mu=\nu=m$. Because the
triangle family in each copy is noncolourable and vertex-disjoint
in $X$ from the other such families, any three-edge-colouring
has at least $m$ bad stars. The displayed colouring has exactly
$m$. Thus the resistance, equivalently the minimum number of
edge deletions needed for a proper three-edge-colouring
\cite[Section 1]{b}, is $m$. For $m=o(n)$ the two bounds give
$\gap(L(X))=3m/4-(1+o(1))m^2/t$.

\paragraph{Scope and disclosure.}
The proof gives existence of the constant $c$. The asymptotic
argument uses the certified local tests of Part I and the written
first-order estimates of Part II. The finite bounds use the
certificates of the uniform companion, including its reliance on
\cite[Section 5]{u} for small obstructions. An OpenAI model
developed the proofs and wrote the preprint. The work awaits review.

\begingroup\small\raggedright

\endgroup
\end{document}